\documentclass[11pt,reqno]{amsart}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{tikz}
\usepackage{url}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Strong tournaments split into two monophonic interval sets, and hull sets of bipartite tournaments}, pdfauthor={Dylan Ireland}}

\calclayout
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem*{question}{Question}

\newcommand{\Rx}{R_x}
\newcommand{\Lx}{L_x}
\newcommand{\file}[1]{\texttt{#1}}

\title[Monophonic interval sets and hull sets]{Strong tournaments split into two monophonic interval sets, and hull sets of bipartite tournaments}
\author{Dylan Ireland}
\date{December 2026}

\begin{document}

\begin{abstract}
A directed path is minimal if no arc goes from one of its vertices to a later one that is not the next. A set $S$ of vertices of a
directed graph is an interval set if every vertex outside $S$ lies on a minimal path between two vertices of $S$, and a hull set if
one reaches all vertices by repeating this step. We prove that the vertex set of every strong tournament with $n\ge4$ vertices is the
union of two disjoint interval sets. So one of them has at most $\lfloor n/2\rfloor$ vertices, which answers a question asked by
Ara\'ujo, Maia, Marcilon, Nisse and Sampaio in 2026. This bound is best possible for every $n\ge4$. Every vertex lies in an interval
set with at most $\lceil n/2\rceil$ vertices, and this is best possible, too. The proof removes a minimal set of vertices such that the
rest is not strong. Any vertex of the first strong component of the rest and any vertex of the last one together cover all removed
vertices. The same authors left the complexity of the least size of a hull set of a bipartite tournament open. We show that it can be
read off from the degrees. If $F$ is the set of sources and sinks, it is $2$ if $F$ is empty, $|F|$ if there are sources and sinks in
the same part or if $F$ contains all vertices, and $|F|+1$ otherwise.
\end{abstract}

\maketitle

\section{Introduction}

\subsection*{Minimal paths and interval sets}

All graphs in this paper are finite directed graphs with at most one arc between any two vertices. We write $u\to v$, and say that
$u$ \emph{dominates} $v$, if there is an arc from $u$ to $v$. All paths are directed, and their vertices are distinct. A path
$v_1,v_2,\dots,v_k$ is \emph{minimal} if there is no arc from $v_i$ to $v_j$ with $i<j-1$. A \emph{tournament} is a graph with exactly
one arc between any two vertices. A path in a tournament is minimal if and only if $v_j\to v_i$ whenever $j\ge i+2$. So it goes forward
step by step, and all other arcs between its vertices go back.

A set $S$ of vertices \emph{covers} a vertex $v$ if $v$ is in $S$ or lies on a minimal path whose two ends are different vertices
of $S$. An \emph{interval set} is a set that covers all vertices of the graph, and the \emph{interval number} $i(T)$ of a graph $T$ is the
least number of vertices in an interval set. These notions were introduced by Ara\'ujo, Maia, Marcilon, Nisse and Sampaio \cite{AMMNS}
under the name of monophonic directed convexity.

Figure~\ref{fig:six} shows a tournament with six vertices. All arcs go from left to right, except $4\to1$ and $6\to4$. The set
$\{1,4,6\}$ is an interval set, because $1,2,4$ and $1,3,4$ and $4,5,6$ are minimal paths. There are longer minimal paths. One of them
is $5,6,4,1,2$: here $5\to6\to4\to1\to2$, and all other arcs between these vertices go from left to right, so they go back along the path.
Therefore $\{2,3,5\}$ is an interval set, too. Two vertices are not enough. We will see in Lemma~\ref{lem:free} that each of the
vertices $2$, $3$ and $5$ is an inner vertex of only one minimal path, namely of $1,2,4$ or $1,3,4$ or $4,5,6$. So a set that covers
$2$ and $3$ contains $1$ and $4$, or $2$ and $3$, and a set that covers $5$ contains $5$, or $4$ and $6$. Hence $i(T)=3$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[>=stealth]
\foreach \i in {1,4,6}
  \node[circle,draw,fill=black!25,inner sep=2.5pt] (a\i) at (1.15*\i,0) {$\i$};
\foreach \i in {2,3,5}
  \node[circle,draw,inner sep=2.5pt] (a\i) at (1.15*\i,0) {$\i$};
\draw[->] (a4) to[bend right=40] (a1);
\draw[->] (a6) to[bend right=40] (a4);
\foreach \i in {2,3,5}
  \node[circle,draw,fill=black!25,inner sep=2.5pt] (b\i) at (1.15*\i+8,0) {$\i$};
\foreach \i in {1,4,6}
  \node[circle,draw,inner sep=2.5pt] (b\i) at (1.15*\i+8,0) {$\i$};
\draw[->,thick] (b5) -- (b6);
\draw[->,thick] (b6) to[bend right=40] (b4);
\draw[->,thick] (b4) to[bend right=40] (b1);
\draw[->,thick] (b1) -- (b2);
\end{tikzpicture}
\caption{A strong tournament with six vertices. Left: the two arcs that go from right to left, and the interval set $\{1,4,6\}$. All
arcs that are not drawn go from left to right. Right: the minimal path $5,6,4,1,2$ and the interval set $\{2,3,5\}$. The two sets are
disjoint and together contain all vertices.}
\label{fig:six}
\end{figure}

The interval number can be as small as $2$ for every $n\ge3$: if $v_i\to v_{i+1}$ for $1\le i<n$, and all other arcs go from the larger
to the smaller index, then the path $v_1,\dots,v_n$ is minimal, and $\{v_1,v_n\}$ is an interval set. How large can it be?

\subsection*{Interval sets of strong tournaments}

A graph is \emph{strong} if there is a path from every vertex to every other vertex. For a minimal path $v_1,\dots,v_k$ of a tournament
with $k\ge3$ we have $v_k\to v_1$, so all its vertices lie in one strong component. Hence the interval number of a tournament is the sum
of the interval numbers of its strong components \cite[Lemma 6]{AMMNS}, and it is enough to study strong tournaments. For every
$\ell\ge1$ the authors of \cite{AMMNS} give a strong tournament with $n=4\ell$ vertices and interval number $n/2$ \cite[Theorem
10]{AMMNS}, see also \cite[Section 4.1]{CCJ}. They show that it is NP-complete to decide whether the interval number of a strong
tournament is at most $2$ \cite[Theorem 14]{AMMNS}, and they ask the following.

\begin{question}[{\cite[Question 12]{AMMNS}}]
Is the bound $i(T)\le\lfloor n/2\rfloor$ valid for every strong tournament $T$ with $n\ge4$ vertices?
\end{question}

The condition $n\ge4$ is necessary, because the directed triangle has interval number $2$. We prove a stronger statement.

\begin{theorem}\label{thm:split}
The vertex set of every strong tournament with $n\ge4$ vertices is the union of two disjoint interval sets.
\end{theorem}

In Figure~\ref{fig:six} the sets $\{1,4,6\}$ and $\{2,3,5\}$ have this property. The complement of a smallest interval set need not be an interval
set: in the same tournament $\{1,4,5\}$ is an interval set, because $5,6,4$ is a minimal path, but $\{2,3,6\}$ does not cover $5$. One of the two sets in
Theorem~\ref{thm:split} has at most half of the vertices. So the answer to the question is yes.

\begin{corollary}\label{cor:half}
Every strong tournament with $n\ge4$ vertices has an interval set with at most $\lfloor n/2\rfloor$ vertices.
\end{corollary}

We can also prescribe one vertex of the interval set.

\begin{theorem}\label{thm:through}
Every vertex of a strong tournament with $n$ vertices lies in an interval set with at most $\lceil n/2\rceil$ vertices.
\end{theorem}

Both bounds are best possible for every $n\ge4$, not only for the multiples of $4$.

\begin{theorem}\label{thm:sharp}
For every $n\ge4$ there is a strong tournament $T_n$ with $n$ vertices such that every interval set of $T_n$ has at least $\lfloor
n/2\rfloor$ vertices, and some vertex of $T_n$ lies in no interval set with fewer than $\lceil n/2\rceil$ vertices.
\end{theorem}

\begin{corollary}\label{cor:all}
Let $T$ be a tournament whose strong components have $n_1,\dots,n_r$ vertices. Then $i(T)\le g(n_1)+\dots+g(n_r)$, where $g(1)=1$,
$g(3)=2$, and $g(m)=\lfloor m/2\rfloor$ for $m\ge4$. For all positive integers $n_1,\dots,n_r$ different from $2$ there is a tournament with
equality.
\end{corollary}

\begin{proof}
The bound follows from Corollary~\ref{cor:half} and \cite[Lemma 6]{AMMNS}. For equality take single vertices, directed triangles and
the tournaments $T_m$ as components, and let every vertex of an earlier component dominate every vertex of a later one.
\end{proof}

\subsection*{Hull sets of bipartite tournaments}

A set of vertices is \emph{convex} if it covers no vertex outside of it. The \emph{hull} of a set $S$ is the smallest convex set that
contains $S$. We get it by repeating the step from a set to the set of all covered vertices. If the hull of $S$ contains all vertices,
then $S$ is a \emph{hull set}, and the \emph{hull number} is the least number of vertices in a hull set. In a strong tournament any two
vertices form a hull set, and so the hull number of a tournament is easy to compute \cite[Lemma 7 and Theorem 9]{AMMNS}.

A graph is \emph{bipartite} if its vertices can be divided into two \emph{parts} such that there is no arc inside a part. It is a
\emph{bipartite tournament} if both parts are not empty and there is exactly one arc between any two vertices of different parts. The
complexity of the hull number was left open for bipartite graphs and for bipartite tournaments \cite[Section 7]{AMMNS}. The public
collection \cite{OMR} contains a proof that the problem is NP-complete for bipartite graphs, and notes that the case of bipartite
tournaments remains open. (It also contains a proof that the interval number for induced paths is NP-complete, which was another question
of \cite{AMMNS}.) For bipartite tournaments there is a simple formula. A \emph{source} is a vertex that no vertex dominates, and a
\emph{sink} is a vertex that dominates no vertex. A source dominates all vertices of the other part, so all sources lie in the same part,
and so do all sinks.

\begin{theorem}\label{thm:hull}
Let $B$ be a bipartite tournament, and let $F$ be the set of all its sources and sinks.
\begin{enumerate}
\item[(a)] If $F$ is empty, then the hull number of $B$ is $2$.
\item[(b)] If $F$ contains all vertices of $B$, or if there are sources and sinks and they lie in the same part, then the hull number of
$B$ is $|F|$.
\item[(c)] In all other cases the hull number of $B$ is $|F|+1$.
\end{enumerate}
\end{theorem}

So the hull number of a bipartite tournament can be read off from the numbers of arcs that enter and leave its vertices.

\subsection*{The idea of the proof of Theorem~\ref{thm:split}}

Remove vertices from $T$ until the rest is no longer strong, but not more than necessary, and let $X$ be the set of the removed
vertices. The strong components of the rest can be put in a row such that all arcs between different components go from left to right.
Let $A$ be the first and $Z$ the last component. Every vertex $x$ in $X$ has an arc to $A$ and an arc from $Z$, because otherwise there
was no need to remove it. So from any vertex of $Z$ we can go through $x$ to any vertex of $A$, and a shortest way of this kind is a
minimal path, because all arcs between $A$ and $Z$ go from $A$ to $Z$, that is, back (Figure~\ref{fig:cut}). Therefore any vertex of $A$
together with any vertex of $Z$ covers the whole set $X$.

By induction $A$ is the union of two disjoint interval sets, and so is $Z$. We join each part of $A$ with one part of $Z$. This gives two sets, and each
of them covers $A$, $Z$ and $X$. Then we add the vertices of $X$ and of the components between $A$ and $Z$ in such a way that both sets cover these
components, too. The theorem is false for components with one or three vertices. But with paths through $x$ even fewer vertices of such a component are
enough to cover it, and only a few small cases have to be treated by hand. The minimal paths that we need are listed in Table~\ref{tab:paths}.

\section{Preliminaries}\label{sec:prelim}

We use four simple facts. The first three hold for every graph $T$.

\emph{Subgraphs.} Let $T[U]$ be the subgraph induced by a set $U$ of vertices. A minimal path of $T[U]$ is a minimal path of
$T$. So a set that contains an interval set of $T[U]$ covers $U$ in $T$. In particular, a set that contains an interval set of $T$ is
an interval set of $T$.

\emph{Duality.} If we reverse all arcs, then strong graphs stay strong, and a minimal path, read backwards, is again a minimal
path. So the interval sets and the hull sets stay the same. The \emph{dual} of a statement is what we get from it by reversing all arcs.

\emph{Shortest paths.} A shortest path in $T[U]$ from a set $P$ to a vertex $s$ is minimal, and only its first vertex lies in $P$,
because otherwise there would be a shorter one. The same is true for a shortest path from a vertex to a set $P$, with the last vertex.

\emph{Triangles.} In a directed triangle $u\to v\to w\to u$ the path $u,v,w$ is minimal. So $\{u,w\}$ is an interval set, and by symmetry any
two vertices of the triangle form an interval set. All strong tournaments with three vertices are directed triangles, and there is no
strong tournament with two vertices.

\section{Minimal cuts}\label{sec:cuts}

Let $T$ be a strong tournament with $n\ge4$ vertices. A \emph{cut} is a set $X$ of vertices such that $T-X$ has at least two vertices and is
not strong. For example, the complement of any two vertices is a cut. The empty set is not a cut. We call a cut $X$ \emph{minimal} if
$X\setminus\{x\}$ is not a cut for any $x\in X$. A cut with the smallest number of vertices has this property, so there are minimal
cuts. For example, $\{4\}$ is a minimal cut of the tournament in Figure~\ref{fig:six}.

From now on let $X$ be a minimal cut. The strong components of $T-X$ can be numbered $C_1,\dots,C_r$, with $r\ge2$, such that for $i<j$
every vertex of $C_i$ dominates every vertex of $C_j$. Put
\[
  A=C_1,\qquad M=C_2\cup\dots\cup C_{r-1},\qquad Z=C_r,\qquad a=|A|,\qquad z=|Z| .
\]
In the example we have $A=\{1\}$, $M=\{2,3,5\}$ and $Z=\{6\}$. The set $M$ may be empty. The tournaments $T[A]$ and $T[Z]$ are strong, every
vertex of $A$ dominates every vertex of $M\cup Z$, and every vertex of $M$ dominates every vertex of $Z$. For $x\in X$ let
\[
  A^+(x)=\{v\in A: x\to v\},\qquad Z^-(x)=\{v\in Z: v\to x\} .
\]
If all arcs are reversed, then $X$ is still a minimal cut and $M$ stays the same, but $A$ and $Z$ change places, and so do $A^+(x)$ and
$Z^-(x)$.

\begin{lemma}\label{lem:nonempty}
For every $x\in X$ the sets $A^+(x)$ and $Z^-(x)$ are not empty.
\end{lemma}

\begin{proof}
Since $X\setminus\{x\}$ is not a cut, the tournament on $A\cup M\cup Z\cup\{x\}$ is strong. So it has an arc that enters $A$ from outside. This
arc comes from $x$, because $A$ dominates $M\cup Z$. The second statement is dual to the first one.
\end{proof}

For $x\in X$ and $s\in A$ let $\Rx(s)$ be a shortest path in $T[A]$ from the set $A^+(x)$ to $s$. It exists because $T[A]$ is strong. Its
first vertex is dominated by $x$, and all its other vertices dominate $x$. If $s\in A^+(x)$, then the path consists of $s$ alone. Dually,
for $t\in Z$ let $\Lx(t)$ be a shortest path in $T[Z]$ from $t$ to the set $Z^-(x)$. Its last vertex dominates $x$, and $x$ dominates all
its other vertices.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[>=stealth]
\draw (0,0) ellipse (1.9 and 0.95);
\draw (5,0) ellipse (1.1 and 0.95);
\draw (10,0) ellipse (1.9 and 0.95);
\node at (0,-1.25) {$A$};
\node at (5,-1.25) {$M$};
\node at (10,-1.25) {$Z$};
\draw[->,line width=1.6pt] (2.1,-0.3) -- (3.7,-0.3);
\draw[->,line width=1.6pt] (6.3,-0.3) -- (7.9,-0.3);
\node[circle,draw,inner sep=2.5pt] (x) at (5,1.8) {$x$};
\node[circle,fill=black,inner sep=1.5pt] (t) at (11.1,-0.25) {};
\node[circle,fill=black,inner sep=1.5pt] (q) at (9.1,0.35) {};
\node[circle,fill=black,inner sep=1.5pt] (p) at (0.9,0.35) {};
\node[circle,fill=black,inner sep=1.5pt] (s) at (-1.1,-0.25) {};
\node at (11.1,-0.55) {$t$};
\node at (-1.1,-0.55) {$s$};
\draw[->,dashed] (t) -- (q);
\draw[->] (q) to[bend right=12] (x);
\draw[->] (x) to[bend right=12] (p);
\draw[->,dashed] (p) -- (s);
\node at (10,-0.35) {$\Lx(t)$};
\node at (0,-0.35) {$\Rx(s)$};
\end{tikzpicture}
\caption{A minimal cut. The vertex $x$ is one of the removed vertices. The thick arrows stand for all arcs between the sets, and
all arcs between $A$ and $Z$ go from $A$ to $Z$. The path from $t$ through $x$ to $s$ is minimal.}
\label{fig:cut}
\end{figure}

\begin{lemma}\label{lem:paths}
Let $x\in X$, $s\in A$, $t\in Z$, $y\in M$, $p\in A^+(x)$ and $q\in Z^-(x)$. The paths in Table~\ref{tab:paths} are minimal.
\end{lemma}

\begin{table}[ht]
\centering
\begin{tabular}{cllllc}
\toprule
row & path & from & to & condition & dual row\\
\midrule
$1$ & $\Lx(t),\ x,\ \Rx(s)$ & $Z$ & $A$ & none & $1$\\
$2$ & $\Lx(t),\ x,\ y$ & $Z$ & $M$ & $x\to y$ & $4$\\
$3$ & $\Lx(t),\ x,\ p,\ y$ & $Z$ & $M$ & $y\to x$ & $5$\\
$4$ & $y,\ x,\ \Rx(s)$ & $M$ & $A$ & $y\to x$ & $2$\\
$5$ & $y,\ q,\ x,\ \Rx(s)$ & $M$ & $A$ & $x\to y$ & $3$\\
$6$ & $p,\ v,\ x$ & $A$ & $x$ & $v\in M\cup Z$ and $v\to x$ & $7$\\
$7$ & $x,\ v,\ q$ & $x$ & $Z$ & $v\in A\cup M$ and $x\to v$ & $6$\\
\bottomrule
\end{tabular}
\caption{Minimal paths through $x$ or from $x$, for all $s\in A$, $t\in Z$, $y\in M$, $p\in A^+(x)$, $q\in Z^-(x)$.}
\label{tab:paths}
\end{table}

\begin{proof}
By duality it is enough to look at rows 1, 2, 3 and 6. These are paths: the last vertex of $\Lx(t)$ dominates $x$, the vertex $x$ dominates
$p$ and the first vertex of $\Rx(s)$, and $p$ dominates $y$ and $v$, because $A$ dominates $M\cup Z$.

We show that all other arcs go back. Inside $\Lx(t)$ and $\Rx(s)$ this holds because these are shortest paths. The vertex $x$ dominates all
vertices of $\Lx(t)$ except the last one, and all vertices of $\Rx(s)$ except the first one dominate $x$. In rows 1, 2 and 3 the vertices in
$Z$ come first, and they are dominated by all vertices in $A\cup M$. What remains is the pair $x,y$ in row 3, where $y\to x$, and the pair $p,x$ in
row 6, where $x\to p$.
\end{proof}

\begin{lemma}\label{lem:covers}
Let $S$ be a set of vertices and $x\in X$.
\begin{enumerate}
\item[(C1)] If $S$ meets two of the three sets $A$, $M$ and $Z$, then $S$ covers $X$.
\item[(C2)] If $S$ contains $s\in A$ and a vertex of $\{x\}\cup M\cup Z$, then $S$ covers all vertices of $\Rx(s)$.
\item[(C3)] If $S$ meets $Z$ and contains a vertex $y\in M$ with $y\to x$, then $S$ covers $A^+(x)$.
\item[(C4)] If $S$ contains $x$ and a vertex of $A^+(x)$, then $S$ covers all vertices of $M\cup Z$ that dominate $x$.
\end{enumerate}
The dual statements are also true. For (C3) and (C4) they are as follows.
\begin{enumerate}
\item[(C3*)] If $S$ meets $A$ and contains a vertex $y\in M$ with $x\to y$, then $S$ covers $Z^-(x)$.
\item[(C4*)] If $S$ contains $x$ and a vertex of $Z^-(x)$, then $S$ covers all vertices of $A\cup M$ that $x$ dominates.
\end{enumerate}
\end{lemma}

\begin{proof}
All paths in rows 1 to 5 contain $x$. Row 1 gives (C1) for $A$ and $Z$, rows 2 and 3 give it for $M$ and $Z$, and rows 4 and 5 for $M$ and $A$.
Statement (C2) follows from rows 1, 4 and 5 and from the part $x,\Rx(s)$ of row 1. Row 3 with all $p\in A^+(x)$ gives (C3), and row 6 gives (C4).
\end{proof}

\begin{lemma}\label{lem:parts}
Let $x\in X$. If $a\ge4$, suppose that Theorem~\ref{thm:split} holds for $T[A]$. Then $A$ is the union of two disjoint sets $A^*(x)$ and $A'(x)$ with
the following properties.
\begin{enumerate}
\item[(P1)] The set $A'(x)$ covers $A$, and it contains a vertex of $A^+(x)$.
\item[(P2)] Let $S$ be a set that contains $A^*(x)$ and a vertex of $\{x\}\cup M\cup Z$. If $S$ covers $A^+(x)$, then $S$ covers $A$.
\item[(P3)] If $a\ge4$, then $A^*(x)$ covers $A$.
\item[(P4)] If $a=3$, then $A^*(x)$ consists of one vertex $s$. If moreover $A^+(x)$ has only one vertex, then $\Rx(s)$ contains all vertices of $A$.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $a\ge4$. Then $A$ is the union of two disjoint interval sets of $T[A]$. By Lemma~\ref{lem:nonempty} at least one of them contains a vertex of
$A^+(x)$. We call this one $A'(x)$, and the other one $A^*(x)$. Both of them cover $A$.

If $a=1$, then $A=A^+(x)$ by Lemma~\ref{lem:nonempty}. We take $A'(x)=A$ and let $A^*(x)$ be empty.

Let $a=3$. We take $A^*(x)=\{s\}$ and $A'(x)=A\setminus\{s\}$ for the following vertex $s$. If $A^+(x)=A$, then $s$ is any vertex of $A$. If only one
vertex of $A$ is outside $A^+(x)$, then $s$ is this vertex. Otherwise $A^+(x)=\{p\}$ by Lemma~\ref{lem:nonempty}, and we name the other two vertices such
that $p\to r\to s\to p$. The only path in $T[A]$ from $p$ to $s$ is $p,r,s$. So $\Rx(s)$ contains all vertices of $A$, which gives (P4). In all
three cases $A'(x)$ contains a vertex of $A^+(x)$, and it covers $A$, because it consists of two vertices of a directed triangle. Moreover every vertex
of $A$ is in $A^+(x)$ or on the path $\Rx(s)$. So (P2) follows from (C2).
\end{proof}

For $Z$ we define $Z^*(x)$ and $Z'(x)$ in the dual way, with $Z^-(x)$ and $\Lx$ in place of $A^+(x)$ and $\Rx$. We use the names (P1) to (P4) also for
the dual properties.

\section{Proof of Theorem~\ref{thm:split}}\label{sec:proof}

We use induction on $n$. Let $n\ge4$, and suppose that the theorem holds for all strong tournaments with at least four and fewer than $n$ vertices. Let
$X$ be a minimal cut, with the notation of Section~\ref{sec:cuts}. Lemma~\ref{lem:parts} gives us the sets $A^*(x)$, $A'(x)$, $Z^*(x)$ and $Z'(x)$ for every
$x\in X$. In each case we name two disjoint sets $S_1$ and $S_2$ whose union contains all vertices, and we show that each of them covers all vertices.

\subsection*{Case 1} Some $x\in X$ dominates all vertices of $M$, and $M$ is not empty or $z\ge4$. (If $M$ is empty, the first condition is true for every
$x\in X$.) We take
\[
  S_1=A^*(x)\cup Z'(x)\cup X,\qquad S_2=A'(x)\cup Z^*(x)\cup M .
\]
The set $S_1$ covers $Z$ by (P1). It contains $x$ and a vertex of $Z^-(x)$, so it covers $A^+(x)$ and $M$ by (C4*). Then it covers $A$ by (P2). The set
$S_2$ covers $A$ by (P1). If $M$ is not empty, then $S_2$ meets $A$ and $M$. So it covers $X$ by (C1) and $Z^-(x)$ by (C3*), and then $Z$ by (P2). If $M$ is
empty, then $z\ge4$, and $S_2$ covers $Z$ by (P3). In particular $A'(x)$ and $Z^*(x)$ are not empty, so $S_2$ covers $X$ by (C1).

If some $x\in X$ is dominated by all vertices of $M$, and $M$ is not empty or $a\ge4$, we take the dual sets.

\subsection*{Case 2} The set $M$ is not empty, and no vertex of $X$ dominates all vertices of $M$ or is dominated by all of them.

Let $x$ be any vertex of $X$. Then $M$ is the union of $M^-=\{y\in M: y\to x\}$ and $M^+=\{y\in M: x\to y\}$, and both sets are not empty.

(a) Suppose that $y\to y'$ for some $y\in M^-$ and $y'\in M^+$. We take
\[
  S_1=A'(x)\cup Z'(x)\cup\{x\},\qquad S_2=A^*(x)\cup Z^*(x)\cup M\cup(X\setminus\{x\}) .
\]
The set $S_1$ covers $A$ and $Z$ by (P1) and $X$ by (C1). It contains $x$, a vertex of $A^+(x)$ and a vertex of $Z^-(x)$, so it covers $M$ by (C4) and
(C4*). For $S_2$ let $w\in A^+(x)$ and $q\in Z^-(x)$. The path $y',q,x,w,y$ is minimal. Indeed we have $y'\to q\to x\to w\to y$, and the other arcs are
$x\to y'$, $w\to y'$, $y\to y'$, $w\to q$, $y\to q$ and $y\to x$. So $S_2$ covers $x$, $A^+(x)$ and $Z^-(x)$. Since it meets $M$, it covers $A$ and $Z$ by
(P2). In the example of Figure~\ref{fig:six} with $X=\{4\}$ we have $M^-=\{2,3\}$ and $M^+=\{5\}$, the path is $5,6,4,1,2$, and we get the two sets of the
figure.

(b) Suppose that $y'\to y$ for all $y\in M^-$ and $y'\in M^+$. We take
\[
  S_1=A^*(x)\cup Z'(x)\cup M^-\cup X,\qquad S_2=A'(x)\cup Z^*(x)\cup M^+ .
\]
The set $S_1$ covers $Z$ by (P1). It meets $Z$ and $M^-$, so it covers $A^+(x)$ by (C3), and then $A$ by (P2). Let $y'\in M^+$, and take $y\in M^-$ and a
vertex $q$ of $Z^-(x)$ in $Z'(x)$. The path $q,x,y',y$ is minimal, because $q\to x\to y'\to y$, and the other arcs are $y'\to q$, $y\to q$ and $y\to x$.
So $S_1$ covers $M^+$.

The set $S_2$ covers $A$ by (P1). It meets $A$ and $M^+$, so it covers $X$ by (C1) and $Z^-(x)$ by (C3*), and then $Z$ by (P2). Let $y\in M^-$, and take
$y'\in M^+$ and a vertex $p$ of $A^+(x)$ in $A'(x)$. The path $y',y,x,p$ is minimal, because $y'\to y\to x\to p$, and the other arcs are $x\to y'$, $p\to
y'$ and $p\to y$. So $S_2$ covers $M^-$.

\subsection*{Case 3} What remains is that $M$ is empty and that each of the numbers $a$ and $z$ is $1$ or $3$.

(a) Let $a=z=1$, $A=\{p\}$ and $Z=\{q\}$. Then $x\to p$ and $q\to x$ for all $x\in X$ by Lemma~\ref{lem:nonempty}, and $X$ has $n-2\ge2$ vertices. We take
$S_1=\{p,q\}$ and $S_2=X$. The set $S_1$ covers $X$ by (C1). For $S_2$ let $x$ and $x'$ be vertices of $X$ with $x\to x'$. The path $x',p,q,x$ is minimal,
because $x'\to p\to q\to x$, and the other arcs are $q\to x'$, $x\to p$ and $x\to x'$. So $S_2$ covers $p$ and $q$.

(b) Suppose that $a=3$ and that $A^+(x)$ has only one vertex for some $x\in X$. We take $S_1=A'(x)\cup Z^*(x)\cup X$ and $S_2=A^*(x)\cup Z'(x)$. The set
$S_1$ covers $A$ by (P1). It contains $x$ and a vertex of $A^+(x)$, so it covers $Z^-(x)$ by (C4), and then $Z$ by (P2). The set $S_2$ covers $Z$ by (P1). It
contains the vertex $s$ of $A^*(x)$ and a vertex of $Z$. So it covers $X$ by (C1), and $A$ by (C2) and (P4). If $z=3$ and $Z^-(x)$ has only one vertex for
some $x\in X$, we take the dual sets.

(c) Let $a=z=3$, and suppose that we are not in case (b). Let $x$ be any vertex of $X$. Then $A^+(x)$ and $Z^-(x)$ have at least two vertices each. So we
can write $A=\{r,p,p'\}$ with $r\to p\to p'\to r$ and $p,p'\in A^+(x)$, and $Z=\{t,q,q'\}$ with $t\to q'\to q\to t$ and $q,q'\in Z^-(x)$. We take
$S_1=\{x,p,q\}$ and $S_2=\{p',r,q',t\}\cup(X\setminus\{x\})$. The set $S_1$ covers $X$ by (C1), $A^+(x)$ by (C4*) and $Z^-(x)$ by (C4). If $r$ is not in
$A^+(x)$, then $r\to x$, and
\begin{equation}\label{eq:r}
  p,\ p',\ r,\ x
\end{equation}
is a minimal path, because $p\to p'\to r\to x$, and the other arcs are $r\to p$, $x\to p$ and $x\to p'$. So $S_1$ covers $r$. Dually, if $t$ is not in
$Z^-(x)$, then $x,t,q',q$ is a minimal path, and $S_1$ covers $t$. The set $S_2$ contains two vertices of each of the directed triangles $T[A]$ and $T[Z]$. So
it covers $A$ and $Z$, and it covers $X$ by (C1).

(d) Now one of the numbers $a$ and $z$ is $3$ and the other one is $1$, and we are not in case (b). By duality let $a=3$ and $Z=\{q\}$.
Then $q\to x$ for all $x\in X$ by Lemma~\ref{lem:nonempty}, and $A^+(x)$ has at least two vertices for all $x\in X$.

Suppose first that every vertex of $A$ is dominated by some vertex of $X$. We take $S_1=X\cup\{q\}$ and $S_2=A$. By (C4*) the set $S_1$ covers $A^+(x)$ for all
$x\in X$, so it covers $A$. For $S_2$ let $x\in X$, and take $w,w'\in A^+(x)$ with $w'\to w$. The path $w,q,x,w'$ is minimal, because $w\to q\to x\to w'$, and
the other arcs are $x\to w$, $w'\to q$ and $w'\to w$. So $S_2$ covers $q$ and $X$.

Suppose now that there is a vertex $r\in A$ that is dominated by no vertex of $X$. Then $A^+(x)=A\setminus\{r\}$ and $r\to x$ for all $x\in X$. We write
$A=\{r,p,p'\}$ with $r\to p\to p'\to r$, and take $S_1=\{p\}\cup X$ and $S_2=\{p',r,q\}$. The set $S_1$ covers $q$ by (C4), and it covers $p'$ and $r$, because
\eqref{eq:r} is a minimal path. The set $S_2$ contains two vertices of the directed triangle $T[A]$. So it covers $A$, and it covers $X$ by (C1).

This completes the proof of Theorem~\ref{thm:split}.\qed

\section{Interval sets through a given vertex}\label{sec:through}

\begin{proof}[Proof of Theorem~\ref{thm:through}]
We use induction on $n$. Let $v$ be a vertex of the strong tournament $T$. For $n=1$ there is nothing to prove, and for $n=3$ any two vertices form an
interval set. If $n\ge5$ is odd, we add $v$ to an interval set with at most $(n-1)/2$ vertices, which exists by Corollary~\ref{cor:half}. If $n=4$, then $v$
lies in one of the two disjoint interval sets of Theorem~\ref{thm:split}. An interval set of $T$ has at least two vertices, so both sets have exactly two.

Let $n\ge6$ be even. If $T-v$ is strong, then it has an interval set with at most $\lfloor(n-1)/2\rfloor=n/2-1$ vertices by Corollary~\ref{cor:half}. Together
with $v$ this is an interval set of $T$.

If $T-v$ is not strong, then $X=\{v\}$ is a minimal cut. We use the notation of Section~\ref{sec:cuts} with $x=v$. Take $p\in A^+(v)$ and $q\in Z^-(v)$. By
induction there is an interval set $S_A$ of $T[A]$ that contains $p$ and has at most $\lceil a/2\rceil$ vertices, and an interval set $S_Z$ of $T[Z]$ that
contains $q$ and has at most $\lceil z/2\rceil$ vertices. Let $A_0$ be the set $A^*(v)$ of Lemma~\ref{lem:parts} if $a\le3$, and an interval set of $T[A]$ with at
most $\lfloor a/2\rfloor$ vertices (Corollary~\ref{cor:half}) if $a\ge4$. In both cases $A_0$ has at most $\lfloor a/2\rfloor$ vertices, and (P2) holds with $A_0$ in place of $A^*(v)$. Let
$Z_0$ be the dual set, with at most $\lfloor z/2\rfloor$ vertices. The following sets are interval sets of $T$.
\begin{enumerate}
\item[(I1)] $\{v\}\cup S_A\cup S_Z$.
\item[(I2)] $\{v\}\cup S_A\cup Z_0$, if every vertex of $M$ dominates $v$.
\item[(I3)] $\{v\}\cup A_0\cup S_Z$, if $v$ dominates every vertex of $M$.
\end{enumerate}
Indeed (I1) covers $A$ and $Z$. Every vertex of $M$ dominates $v$ and is covered by (C4), or it is dominated by $v$ and is covered by (C4*). The set (I2) covers
$A$. By (C4) it covers $M$ and $Z^-(v)$. Since it contains $v$, it covers $Z$ by (P2). The set (I3) is dual to (I2).

Let $\alpha$ and $\zeta$ be the remainders of $a$ and $z$ modulo $2$, and let $\mu=|M|$. Then $n=a+z+\mu+1$. The set (I1) has at most $1+(a+\alpha)/2+(z+\zeta)/2$
vertices. This is $n/2+(\alpha+\zeta+1-\mu)/2$, and it is at most $n/2$ if $\mu\ge\alpha+\zeta+1$. Otherwise $\mu\le\alpha+\zeta-1$, because $n$ is even, and so $\mu$
and $\alpha+\zeta+1$ are both even or both odd. Then either $\mu=0$ and one of the numbers $\alpha$ and $\zeta$ is $1$ and the other one is $0$, or
$\mu=\alpha=\zeta=1$. In both cases $\mu=\alpha+\zeta-1$. So (I2) has at most $1+(a+\alpha)/2+(z-\zeta)/2=n/2+(\alpha-\zeta+1-\mu)/2=n/2+1-\zeta$ vertices, and in
the same way (I3) has at most $n/2+1-\alpha$ vertices. If $\mu=0$, we take (I2) if $\zeta=1$, and (I3) if $\alpha=1$. If $\mu=1$, we take (I2) if the vertex of $M$
dominates $v$, and (I3) if it is dominated by $v$.
\end{proof}

\section{Sharp examples}\label{sec:sharp}

Let $n=4\ell+j$ with $\ell\ge1$ and $0\le j\le3$. We arrange $n$ vertices in a row from left to right. The row begins with $\ell$ blocks
$B_1,\dots,B_\ell$, where $B_i$ consists of the vertices $a_i,b_i,c_i,d_i$ in this order. If $j$ is odd, the block $B_1$ gets one more vertex $e$ between
$c_1$ and $d_1$. If $j\ge2$, two more vertices $f$ and $g$ follow after $B_\ell$. In the tournament $T_n$ all arcs go from left to right, except the
following \emph{back arcs}:
\[
  d_i\to a_i\ \ (1\le i\le\ell),\qquad a_{i+1}\to d_i\ \ (1\le i<\ell),\qquad g\to d_\ell\ \ (\text{if }j\ge2).
\]
Figure~\ref{fig:sharp} shows $T_{11}$, and $T_6$ is the tournament in Figure~\ref{fig:six}. For $j=0$ these are the tournaments in \cite[Theorem
10]{AMMNS}, and for them Lemma~\ref{lem:free} and the first part of the proof below are known from there.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[>=stealth]
\foreach \i/\lab in {1/a_1,5/d_1,6/a_2,9/d_2,11/g}
  \node[circle,draw,fill=black!25,minimum size=7mm,inner sep=0pt] (v\i) at (1.35*\i,0) {$\lab$};
\foreach \i/\lab in {2/b_1,3/c_1,4/e,7/b_2,8/c_2,10/f}
  \node[circle,draw,minimum size=7mm,inner sep=0pt] (v\i) at (1.35*\i,0) {$\lab$};
\draw[->] (v5) to[bend right=30] (v1);
\draw[->] (v6) -- (v5);
\draw[->] (v9) to[bend right=30] (v6);
\draw[->] (v11) to[bend right=40] (v9);
\end{tikzpicture}
\caption{The back arcs of $T_{11}$. The gray vertices form an interval set, and the white vertices are the free vertices.}
\label{fig:sharp}
\end{figure}

The tournament $T_n$ is strong. In each block we can go from $a_i$ to the right through all vertices, and $d_i\to a_i$ leads back. The arcs
$a_i\to a_{i+1}\to d_i$ connect neighboring blocks in both directions, and $d_\ell\to f\to g\to d_\ell$.

We call the vertices $b_i$, $c_i$, $e$ and $f$ \emph{free}. They lie on no back arc. A back arc $w\to u$ \emph{jumps over} the vertices between $u$ and
$w$ in the row. The back arc $d_i\to a_i$ jumps over the free vertices of $B_i$ and over nothing else, $g\to d_\ell$ jumps over $f$, and
$a_{i+1}\to d_i$ jumps over no vertex. So exactly one back arc jumps over each free vertex $v$. We call it $w_v\to u_v$.

\begin{lemma}\label{lem:free}
If a free vertex $v$ is an inner vertex of a minimal path in $T_n$, then this path is $u_v,v,w_v$.
\end{lemma}

\begin{proof}
Let $u$ be the vertex before $v$ on the path, and $w$ the vertex after $v$. Since $v$ lies on no back arc, $u$ is to the left of $v$ and $w$ is
to the right of $v$. The path is minimal, so $w\to u$. This is a back arc that jumps over $v$. Hence $u=u_v$ and $w=w_v$.

Suppose that there is a vertex $u'$ before $u$ on the path. Then $v\to u'$, and so $u'$ is to the right of $v$. Now $u'\to u$ is a back arc that jumps
over $v$, and $u'=w_v=w$. This is impossible, because the vertices of a path are distinct. Dually there is no vertex after $w$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:sharp}]
Let $S$ be an interval set of $T_n$. By Lemma~\ref{lem:free} the set $S$ contains every free vertex $v$ or both $u_v$ and $w_v$. So for every
block $B_i$ it contains $a_i$ and $d_i$, or all free vertices of $B_i$, and there are at least two of them. If $j\ge2$, then $S$ also contains
$f$ or $g$. Therefore $|S|\ge2\ell+\lfloor j/2\rfloor=\lfloor n/2\rfloor$.

If $n$ is even, then $\lceil n/2\rceil=\lfloor n/2\rfloor$, and the second statement follows from the first one. If $n$ is odd, then $B_1$ has the three free
vertices $b_1,c_1,e$. An interval set $S$ with $b_1\in S$ contains also $a_1$ and $d_1$, or $c_1$ and $e$. So it contains at least three
vertices of $B_1$, and $|S|\ge\lfloor n/2\rfloor+1=\lceil n/2\rceil$.
\end{proof}

\section{Hull sets of bipartite tournaments}\label{sec:hull}

Let $B$ be a bipartite tournament with the parts $P$ and $Q$. If $u\to v\to w$, then $u$ and $w$ lie in the same part and are not joined by an
arc. So $u,v,w$ is a minimal path, and we have the following rule.
\begin{enumerate}
\item[(H)] If $u\to v\to w$, then every convex set that contains $u$ and $w$ also contains $v$.
\end{enumerate}

\begin{lemma}\label{lem:strong}
If $B$ is strong, then any two vertices of $B$ form a hull set.
\end{lemma}

\begin{proof}
Let $S$ be a convex set with at least two vertices, and suppose that the set $R$ of the other vertices is not empty. A shortest path of $B$ between
two vertices of $S$ is minimal, so it lies in $S$. Hence $B[S]$ is strong. In particular, it has arcs from $P$ to $Q$ and arcs from $Q$ to $P$.

By (H) a vertex in $R$ cannot be dominated by a vertex of $S$ and dominate another one. So $R$ is the disjoint union of the set $R_1$ of the
vertices that are dominated by all vertices of $S$ in the other part, and the set $R_2$ of the vertices that dominate all vertices of $S$ in the other
part. Since $B$ is strong, an arc leads from $S$ to $R$, and from its end a path leads back to $S$. This path starts in $R_1$, and its last vertex before
it reaches $S$ is in $R_2$. So it contains an arc $w\to w'$ with $w\in R_1$ and $w'\in R_2$. By symmetry let $w\in P$ and $w'\in Q$. Take an arc
$p\to q$ of $B[S]$ with $p\in P$ and $q\in Q$. Then $q\to w\to w'\to p$. The path $q,w,w',p$ is minimal, because $q,w'$ and $w,p$ are pairs of vertices in
the same part, and $p\to q$. So $w\in S$, a contradiction.
\end{proof}

Let $C_1,\dots,C_r$ be the strong components of $B$, numbered such that no arc goes from a later to an earlier component. So a vertex dominates all
vertices of later components that lie in the other part. A component is \emph{trivial} if it has only one vertex. The other components are strong
bipartite tournaments and meet both parts. A source or a sink forms a trivial component.

\begin{lemma}\label{lem:component}
Let $C$ be a component that is not trivial, and let $H$ be a convex set that contains a vertex $x\in C$ and another vertex $x'$ in the same part as $x$.
Then $H$ contains all vertices of $C$.
\end{lemma}

\begin{proof}
If $x'\in C$, we use Lemma~\ref{lem:strong} for $B[C]$, because minimal paths of $B[C]$ are minimal paths of $B$. If $x'$ lies in a later component, let
$v\in C$ be a vertex that $x$ dominates. Then $x\to v\to x'$, so $v\in H$ by (H), and we use Lemma~\ref{lem:strong} for $x$ and $v$. If $x'$ lies
in an earlier component, the proof is dual.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:hull}]
A source or a sink is never an inner vertex of a path. So all vertices except one vertex of $F$ form a convex set, and every hull set contains $F$. A
single vertex is a convex set, too. So the hull number is at least $|F|$ and at least $2$.

(a) Let $F$ be empty. If $B$ is strong, we use Lemma~\ref{lem:strong}. Otherwise $C_1$ and $C_r$ are not trivial, because the vertex of a trivial first
component is a source, and that of a trivial last component is a sink. Let $H$ be the hull of two vertices, one in $P\cap C_1$ and one in $P\cap C_r$. By
Lemma~\ref{lem:component} it contains $C_1$ and $C_r$. Every other vertex is dominated by a vertex of $C_1$ and dominates a vertex of $C_r$, so it is in $H$
by (H).

(b) If $F$ contains all vertices, there is nothing to prove. Otherwise let $P$ be the part that contains a source $p$ and a sink $p'$. By (H) the
hull of $F$ contains every $v\in Q$, because $p\to v\to p'$. A vertex of $P$ outside $F$ is dominated by a vertex of $Q$ and dominates another one, so it is in
the hull, too.

(c) Now $F$ is not empty. By duality and symmetry we may assume that $P$ contains a source $p$. Then all sources are in $P$, and no sink is in $P$. A path
between two vertices of $F$ starts at a source in $P$ and ends at a sink in $Q$, and the source dominates the sink. So a minimal path between two vertices
of $F$ has no inner vertex, and $F$ is convex. Since there are vertices outside $F$, the hull number is at least $|F|+1$.

Let $C_j$ be the last component that meets $P$, and let $x\in P\cap C_j$. If $x$ were a source, then $C_j=\{x\}$, and all vertices of $Q$ would lie in later
components than all vertices of $P$. So all arcs would go from $P$ to $Q$, and $F$ would contain all vertices. Hence $x$ is not in $F$. Let $H$ be the hull of
$F\cup\{x\}$. Let $v\in Q$ be a vertex that is not a sink. It dominates a vertex of $P$, so it lies in one of the components $C_1,\dots,C_j$. If $v\in C_j$, then
$C_j$ is not trivial, and $v\in H$ by Lemma~\ref{lem:component} with $x'=p$. Otherwise $p\to v\to x$, and $v\in H$ by (H). So $H$ contains $Q$, and
as in (b) it contains $P$. Hence $F\cup\{x\}$ is a hull set with $|F|+1$ vertices.
\end{proof}

\section{Remarks}\label{sec:open}

\subsection*{An algorithm}

The proof of Theorem~\ref{thm:split} gives an algorithm with polynomial running time that finds two disjoint interval sets, and for each of them and every
vertex outside of it a minimal path that contains this vertex. To find a minimal cut, one starts with the complement of two vertices and takes out vertices
one by one, as long as the rest is a cut. Then one goes on with $T[A]$ and $T[Z]$. This takes $O(n)$ steps, because $A$ and $Z$ are disjoint. The interval
number itself cannot be computed in polynomial time unless P = NP \cite[Theorem 14]{AMMNS}.

\subsection*{Shortest paths}

If only shortest paths are allowed in the definition of an interval set, as in \cite{AMMP}, then $\lfloor n/2\rfloor$ vertices are not always enough. Take
the vertices $1,2,3,4,5$, and let all arcs go from left to right except $4\to1$ and $5\to2$. For minimal paths $\{2,3\}$ is an interval set, because $3,5,2$
and $3,4,1,2$ are minimal. For shortest paths one can check that no two vertices are enough. Among all strong tournaments with $4\le n\le10$ vertices only three
need more than $\lfloor n/2\rfloor$ vertices for shortest paths, two with $n=5$ and one with $n=7$. We do not know whether $\lfloor n/2\rfloor$ vertices are always
enough for shortest paths if $n\ge8$.

\section{Programs}

Two programs in Python accompany this paper as ancillary files. They need no packages and run in less than a minute each. The program \file{verify.py} knows
only the definitions. It checks Theorems~\ref{thm:split} and~\ref{thm:through} and the remark on shortest paths for $n\le7$, Lemma~\ref{lem:free} and
Theorem~\ref{thm:sharp} for $n\le14$, Theorem~\ref{thm:hull} for all bipartite tournaments with at most $7$ vertices, and the examples. The program
\file{second\_check.py} shares no code with it. It consists of the proofs of Theorems~\ref{thm:split}, \ref{thm:through} and~\ref{thm:hull}, written as
algorithms. For a given graph it builds the sets together with the minimal paths that the proof names, and then it tests these paths against the definition.
It does this for small graphs, for random strong tournaments with up to $60$ vertices and for random bipartite tournaments with up to $24$ vertices, and every
case of the proofs occurs. The numbers for shortest paths in Section~\ref{sec:open} come from a third program, \file{larger\_orders.cpp}, and from lists of strong
tournaments from the package nauty \cite{MP}. The same run confirms Theorem~\ref{thm:split} for $n\le10$. No computation is used in the proofs.

\subsection*{Acknowledgments}
The proofs, the programs and the text were made with generative AI tools under the author's direction. The author takes full responsibility for the
contents.


\begin{thebibliography}{9}
\raggedright

\bibitem{AMMNS}
J. Ara\'ujo, A. K. Maia, T. Marcilon, N. Nisse, and R. M. Sampaio, The monophonic directed convexities, preprint, version 1, 10 November
2026. \href{https://arxiv.org/abs/2611.14191v1}{arXiv:2611.14191v1}.

\bibitem{AMMP}
J. Ara\'ujo, A. K. Maia, P. P. Medeiros, and L. Penso, On the hull and interval numbers of oriented graphs, \emph{Discrete Appl. Math.} \textbf{387}
(2026), 76-91. \href{https://arxiv.org/abs/2210.01598}{arXiv:2210.01598}.

\bibitem{CCJ}
I. C. Capozzoli, Y. S. Couto, and E. Junchaya, Interval number for tournaments in $P_3$-convexity, preprint, version 1, 18 September 2026.
\href{https://arxiv.org/abs/2609.22640v1}{arXiv:2609.22640v1}.

\bibitem{MP}
B. D. McKay and A. Piperno, Practical graph isomorphism, II, \emph{J. Symbolic Comput.} \textbf{60} (2014), 94-112.
\href{https://arxiv.org/abs/1301.1493}{arXiv:1301.1493}.

\bibitem{OMR}
\file{open-math-results}, public collection of proofs by the GitHub user \file{kolinhuang0427}, folders \file{araujo-2611.14191-bipartite-hull} and
\file{araujo-2611.14191-strong-monophonic-interval}, added on 28 November 2026 with commit \file{4b2f97a9}.
\url{https://github.com/kolinhuang0427/open-math-results}.

\end{thebibliography}
\end{document}